\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.13in,right=1.13in,top=1in,bottom=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The endpoint multilinear restriction estimate},pdfauthor={Mark Lewko}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\D}{\mathcal D}
\newcommand{\V}{\mathcal V}
\newcommand{\Q}{\mathcal Q}
\newcommand{\cR}{\mathcal R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\dd}{\,d}
\newcommand{\Int}{\int_{\R^{d+1}}}
\newcommand{\ee}{\mathbf e}
\newcommand{\tp}{^{\mathsf T}}
\newcommand{\smhead}[1]{\par\medskip\noindent{\bfseries #1.}\enspace}
\allowdisplaybreaks[2]
\title{The endpoint multilinear restriction estimate}
\author{Mark Lewko}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove the global endpoint multilinear restriction estimate for
the paraboloid in $\R^{d+1}$. If every simplex with one vertex in
each of the $d+1$ frequency sets has volume comparable to $\theta$,
we obtain the sharp factor $\theta^{-1/d}$ in the integral of the
$2/d$ power of the product of the extensions. The argument applies
to indefinite and degenerate quadratic forms and, in three
dimensions, to small smooth perturbations of the paraboloid.
The main step is an estimate for a determinant of Schr\"odinger
solutions and their spatial derivatives which requires no
transversality assumption.
\end{abstract}

\section{Introduction}

Let $d\geq 2$ and write $e(t):=e^{2\pi i t}$. The extension operator
for the paraboloid in $\R^{d+1}$ is given by
\[
 Ef(t,x):=\int_{\R^d} f(\xi)e(x\cdot\xi-t|\xi|^2/2)\dd\xi.
\]
In three dimensions the problem we consider takes a particularly
simple form. Let $U_0,U_1,U_2$ be bounded measurable subsets of
the plane and suppose that every triangle with one vertex in each
of the three sets has area between $\theta$ and $2\theta$, where
$\theta>0$. We will show that
\[
       \int_{\R^3}|Ef_0\,Ef_1\,Ef_2|\dd x\dd t
           \lesssim\theta^{-1/2}\|f_0\|_2\|f_1\|_2\|f_2\|_2
\]
whenever $f_j$ is supported on $U_j$. The implied constant is
absolute. In particular, no further restriction is placed on the
shapes or relative sizes of the three sets.

To state the problem in general let $U_j\subset\R^d$ be bounded
measurable sets and let $h_j$ be smooth real functions on
neighborhoods of $\overline{U_j}$, $0\leq j\leq d$. Write
\[
 E_j f(t,x):=\int_{U_j} f(\xi)e(x\cdot\xi-th_j(\xi))\dd\xi.
\]
We use Lebesgue measure in the parameter domain. Put
$v_j:=\nabla h_j$ and let
\[
 N_j(\xi):=\binom{1}{v_j(\xi)},\qquad
 \Delta(\xi_0,\ldots,\xi_d):=\det[N_0(\xi_0),\ldots,N_d(\xi_d)] .
\]
Thus $N_j(\xi)$ is a normal to the graph of $-h_j$ at
$(-h_j(\xi),\xi)$. The sets are said to be transverse if $|\Delta|$
is bounded below by a positive constant on their product. For the
paraboloid, subtracting the first column from the others gives
\[
   |\Delta|=|\det[\xi_1-\xi_0,\ldots,\xi_d-\xi_0]|,
\]
which is $d!$ times the volume of the simplex with vertices
$\xi_0,\ldots,\xi_d$.

The endpoint case of the multilinear restriction conjecture of
Bennett, Carbery and Tao \cite[Conjecture~1.3 and Remark~1.5]{BCT}
asks whether under the transversality condition one has
\begin{equation}\label{goal}
 \Int\prod_{j=0}^d |E_j f_j(t,x)|^{2/d}\dd x\dd t
       \leq C\prod_{j=0}^d\|f_j\|_2^{2/d}
\end{equation}
for all $f_j\in L^2(U_j)$. When the $h_j$ are affine the functions
$|E_j f_j|$ are constant on lines parallel to $N_j$. Taking the
normals as coordinate vectors, \eqref{goal} follows from the
Loomis--Whitney inequality \cite{LW} and Plancherel's theorem.
In this case one can take $C=|\Delta|^{-1/d}$. We will see in
Section~\ref{sharp} that this is also the limiting best constant
as the sets shrink to transverse points in the quadratic case.

In three dimensions Bennett \cite{Bennett04} proved a trilinear
estimate for the paraboloid with the product in $L^2$ and the
inputs in $L^{4/3}$. Bennett, Carbery and Wright
\cite[Theorem~8]{BCW} extended this result to sufficiently small
pieces of transverse surfaces. In Remark~6 following that
theorem they conjectured the estimate with the product in $L^1$
and the inputs in $L^2$, which is \eqref{goal} for $d=2$.

Bennett, Carbery and Tao \cite[Theorem~1.16]{BCT} showed that if the
integral in \eqref{goal} is restricted to a ball of radius $R\geq2$
one may take $C=C_\epsilon R^\epsilon$ for every $\epsilon>0$.
Their proof proceeds by induction on scales using a multilinear
Kakeya estimate. Bejenaru \cite{Bej} gave a shorter proof which
avoids the appeal to the Kakeya estimate. One important application
of the local estimate is the work of Bourgain and Guth \cite{BG}
on the linear restriction problem.

The endpoint multilinear Kakeya theorem of Guth \cite{Guth}
(see also Carbery and Valdimarsson \cite{CV}) allows one to replace
$R^\epsilon$ by a power of $\log R$, as observed by Bennett
\cite[Theorem~4.2]{Bennett}. Tao \cite[Theorem~1.7]{Tao} proved a
global estimate with $2/d$ replaced on both sides of \eqref{goal}
by any larger finite exponent.

A second question concerns the dependence of $C$ on the
transversality of the sets. For three pieces of a compact patch
of the paraboloid in $\R^3$, Ramos \cite[Theorem~2]{Ramos}
obtained the factor $\theta^{-1/2}$ in the example above with a
loss of a power of $\log R$ on a ball of radius $R$. Ponce Vanegas
\cite{PV} proved the corresponding result for the hyperbolic
paraboloid. On a fixed compact patch, replacing the graph normals
by unit normals changes $|\Delta|$ by a bounded factor.

We prove the following global estimate.

\begin{theorem}\label{main}
Let $A$ be a real symmetric $d$ by $d$ matrix and suppose that
\begin{equation}\label{quadratic}
 h_j(\xi)=\tfrac12\sigma_j\,\xi\cdot A\xi+b_j\cdot\xi+c_j,
 \qquad \sigma_j\in\{-1,1\}.
\end{equation}
If for some $\theta>0$ and $K\geq1$ one has
\begin{equation}\label{comp}
             \theta\leq|\Delta(\xi_0,\ldots,\xi_d)|\leq K\theta
             \qquad (\xi_j\in U_j),
\end{equation}
then
\begin{equation}\label{mainest}
 \Int\prod_{j=0}^d |E_j f_j(t,x)|^{2/d}\dd x\dd t
 \lesssim_{d,K}\theta^{-1/d}\prod_{j=0}^d\|f_j\|_2^{2/d}.
\end{equation}
The implied constant is independent of $A$, the affine terms and
the sets $U_j$.
\end{theorem}

In particular \eqref{goal} holds for any fixed transverse sets.
To obtain the stated dependence on $\theta$ we use both inequalities
in \eqref{comp}. The power of $\theta$ is sharp already for the
standard paraboloid. Indeed, replacing $f_j$ by $r^{-d/2}f_j(\cdot/r)$
preserves the norms, multiplies $|\Delta|$ by $r^d$ and multiplies
the integral in \eqref{mainest} by $r^{-1}$.

The matrix $A$ may be indefinite or singular. In
Corollary~\ref{multiples} we allow the absolute values of the
coefficients $\sigma_j$ to vary by a small factor. In three
dimensions we can also perturb the three phases independently.

\begin{theorem}\label{smooth}
Let $d=2$, $U_j\subset B(0,1)$ and $h_j$ be smooth on $B(0,2)$.
There is an absolute constant $\delta>0$ such that if
\[
 \|D^2h_j-\sigma_j I\|_{C^{16}(B(0,2))}\leq\delta,\qquad
 \sigma_j\in\{-1,1\},\quad 0\leq j\leq2,
\]
then \eqref{comp} implies
\[
 \int_{\R^3}|E_0 f_0\,E_1 f_1\,E_2 f_2|\dd x\dd t
       \lesssim_K\theta^{-1/2}\prod_{j=0}^2\|f_j\|_2 .
\]
\end{theorem}

For example, let $S_0,S_1,S_2$ be subsets of a single sufficiently
small cap on the unit sphere in $\R^3$. If
$\theta\leq|\det[\omega_0,\omega_1,\omega_2]|\leq K\theta$
whenever $\omega_j\in S_j$, then
\[
  \int_{\R^3}\prod_{j=0}^2|\widehat{f_j\,d\sigma}(y)|\dd y
       \lesssim_K\theta^{-1/2}\prod_{j=0}^2\|f_j\|_{L^2(d\sigma)}
\]
for $f_j$ supported on $S_j$, where $d\sigma$ is surface measure.

Indeed, near the north pole we may take
$h(\xi)=1-\sqrt{1-|\xi|^2}$, up to translation of the graph.
The graph normals differ from the unit normals by factors comparable
to one, and the surface measure has bounded density in these
coordinates. Now $h_r(\xi):=r^{-2}h(r\xi)$ satisfies
$D^2h_r\to I$ in $C^{16}(B(0,2))$. This change of scale multiplies
the determinant by $r^{-2}$ and the ratio of the integral to the
product of the norms by $r$. Thus Theorem~\ref{smooth} gives the
assertion. The same argument works in a neighborhood of any elliptic
point of a smooth surface in $\R^3$, since by a linear change of
variables and a choice of sign we may arrange that $D^2h(0)=I$.

In Section~\ref{other} we treat cylinders in arbitrary dimension
and collections of cone patches together with a hyperplane.
The argument leaves open the case of general transverse
hypersurfaces. In Section~\ref{discrete} we show that the uniform
endpoint problem for Lipschitz graphs of small slope is equivalent
to an inequality for trigonometric polynomials with constant one.
We prove this inequality in a special case.

\smhead{Outline of the proof}
Consider first the paraboloid. Let $u_j=Ef_j$. If we insert
$\Delta$ into the frequency integral for $\prod_j u_j$, then by
multilinearity we obtain the determinant
\[
 \D(f_0,\ldots,f_d):=
 \det\begin{pmatrix}
 u_0&\cdots&u_d\\
 (2\pi i)^{-1}\nabla u_0&\cdots&(2\pi i)^{-1}\nabla u_d
 \end{pmatrix}.
\]
For general phases we write $\D:=\det[E_0(N_0f_0),\ldots,E_d(N_df_d)]$.
Once we have estimated $\D$ we can recover the product on transverse
sets by expanding $1/\Delta$ in a Fourier series.

Why is it easier to estimate this determinant? A solution $u$ of
the free Schr\"odinger equation satisfies conservation laws for its
mass and momentum. The corresponding matrix of densities and fluxes
is, apart from a second derivative of $|u|^2$, the real part of
the outer product of the column above with itself. Summing over
$j$ and taking a determinant thus gives a natural way of estimating
$|\D|^2$.

Serre \cite{Serre,Serre2} proved integral estimates for determinants
of positive symmetric matrices with divergence free rows. As
observed in \cite[Section~1.1]{Serre}, the matrix arising in the
Schr\"odinger equation need not be positive. The difficulty here is
precisely the term involving the second derivatives of the density.

Following an idea in the work of OpenAI \cite[Section~4]{OAI} on
local smoothing, we solve a Monge--Amp\`ere equation on each time
slice. We choose a positive definite spatial Hessian $H$ so that
$\det H=\rho$, where $\rho$ is the total mass density. This choice
is dictated by the arithmetic-geometric mean inequality at the end
of Lemma~\ref{time}. To handle the second derivatives we write
\[
             D^2\rho=\rho D^2\log\rho+
                     \frac{\nabla\rho\,\nabla\rho\tp}{\rho}.
\]
We will see that the first term has the desired sign after
integration by parts and the second gives exactly the contribution
of the imaginary part of the first column of the Gram matrix.

For related uses of the mass and momentum identities see the
bilinear virial estimates of Planchon and Vega \cite[Theorem~2.3]{PlV}.
The same determinant of derivatives occurs in an identity of
Bennett and Iliopoulou \cite[(1.19)]{BI}. In their identity the
space-time variables sum to zero. Here all the waves are evaluated
at the same point.

The proof for fixed transverse sets is complete at the beginning
of Section~\ref{volume}. To get the sharp dependence on $\theta$
we optimize the estimate for $\D$ over the choice of coordinates
and the relative sizes of the inputs. This gives a bound in terms
of the mean square of $\Delta$ and allows us to use sets of
arbitrary eccentricity. Sections~\ref{two} and~\ref{end} contain
the additional arguments needed for Theorem~\ref{smooth}.

\medskip
\noindent\textit{Acknowledgments and AI usage.}
ChatGPT contributed substantially to the development of the proofs
and was used to search the literature, check the arguments and write
the manuscript.

\section{The determinant estimate}\label{detsec}

We may assume in both theorems that all $\sigma_j=1$. Indeed,
replacing $h_j(\xi)$ by $-h_j(-\xi)$ and $f_j(\xi)$ by
$\overline{f_j(-\xi)}$ on $-U_j$ conjugates the extension and preserves the
normal at the corresponding point. We make this reduction before
forming $\D$.

Write $q:=2/d$, $M:=\sum_{j=0}^d\|f_j\|_2^2$. We will need the
following estimate with some freedom in the choice of coordinates.
The reader interested only in \eqref{goal} for fixed transverse
sets can take $P=I$ and $a=0$.

\begin{proposition}\label{detest}
Suppose the phases are given by \eqref{quadratic} with all
$\sigma_j=1$. For any invertible real $d$ by $d$
matrix $P$ and $a\in\R^d$,
\begin{equation}\label{basic}
 \Int|\D(f_0,\ldots,f_d)|^q\dd x\dd t
 \leq \frac{(M|\det P|)^{1/d}}{d}
 \sum_{i=1}^d\sum_{j=0}^d
 \|f_j\|_2\,\| (P^{-1}(v_j-a))_i f_j\|_2 .
\end{equation}
\end{proposition}

Subtracting $a\cdot\xi$ from every phase amounts to translating $x$
by $ta$ and subtracting multiples of the first row from the other
rows in the determinant. We can thus assume $a=0$.

We first estimate the integral over a bounded time interval on a
flat torus $\T$ with Lebesgue measure. The only term depending on
the length of the interval will tend to zero as the periods tend
to infinity. We can then let the interval increase to the real line.

All derivatives, unless otherwise indicated, are in the spatial
variables. For a real symmetric matrix $H$ put $H[z]:=z^*Hz$ for
$z\in\mathbb C^d$, where $*$ denotes conjugate transpose. Write
$H:S:=\sum_{i,k}H_{ik}S_{ik}$.

Given a smooth positive density $\rho$ and a constant positive
definite matrix $B$ with determinant equal to the mean of $\rho$,
we take the mean zero periodic solution $\phi$ of
\begin{equation}\label{MA}
           H:=B+D^2\phi>0,\qquad \det H=\rho .
\end{equation}
Existence, smoothness and uniqueness follow from the periodic
Monge--Amp\`ere theorem of Y.~Y. Li \cite{Li},
stated in \cite[Theorem~0.2]{CL}. Write $K_H:=\cof H=\rho H^{-1}$. The
columns of $K_H$ have zero divergence, as is seen by expanding
the minors and commuting derivatives. Thus the linearization
of \eqref{MA} is
\[
       g\longmapsto K_H:D^2g=\Div(K_H\nabla g).
\]
If $\rho$ varies smoothly with $t$ and has fixed mean, so does $\phi$.
Indeed this linearization is an isomorphism between the mean zero
spaces $C^{2,\alpha}$ and $C^{0,\alpha}$ by ellipticity and the
energy identity. The integral of the determinant is fixed, as one
sees by integrating the linearization along $s\phi$, $0\leq s\leq1$.
The assertion follows by the implicit function theorem.

We will use the following simple bound. For any period $w$ of the
torus, comparison of the convex function $x\cdot Bx/2+\phi(x)$
with its tangent plane at $x$, evaluated at $x\pm w$, gives
\begin{equation}\label{gradient}
            |w\cdot\nabla\phi(x)|\leq \tfrac12 B[w].
\end{equation}

\begin{lemma}\label{sign}
For $H$ as in \eqref{MA} and any real symmetric matrix $A$ we have
\[
   \Q:=-\int_{\T}\rho\,(AHA):D^2\log\rho\dd x\geq0 .
\]
\end{lemma}
\begin{proof}
Write $T_i:=\partial_i H$. We sum over repeated spatial indices.
Differentiating $\log\det H$ twice and using
$\partial_{ij}H=D^2H_{ij}$ gives
\[
 \rho\,\partial_{ij}\log\rho
  =K_H:D^2H_{ij}-\rho\,\tr(H^{-1}T_iH^{-1}T_j).
\]
Multiplying by $(AHA)_{ij}$ and integrating by parts gives
\begin{equation}\label{twoforms}
 \Q=\int_{\T}\rho\left((H^{-1})_{kl}\tr(A T_k A T_l)
            +(AHA)_{ij}\tr(H^{-1}T_iH^{-1}T_j)\right)\dd x .
\end{equation}
If $A$ is positive semidefinite both terms are nonnegative.
For general $A$ we consider their sum at a fixed point. Choose
coordinates $x=Ly$ so that at this point $L\tp HL=I$ and
$L^{-1}AL^{-\mathsf T}$ is diagonal with entries $\alpha_i$.
One can take $L=H^{-1/2}O$ for a suitable orthogonal matrix $O$.
The expression in parentheses is unchanged, since each lower
index of $H$ and $D^3\phi$ is paired with an index of $H^{-1}$
or $A$, which transform by the inverse change of coordinates.
Writing $T_{ijk}$ for the third derivatives in these coordinates,
the expression is
\begin{equation}\label{sumofsquares}
 \sum_{i,j,k}(\alpha_i\alpha_j+\alpha_i^2)T_{ijk}^2
   =\frac12\sum_{i,j,k}(\alpha_i+\alpha_j)^2 T_{ijk}^2\geq0,
\end{equation}
by symmetry. This proves the lemma.
\end{proof}

\smhead{The two conservation laws}
On $\T$ take finite sums over the dual lattice, and write
\[
 u_j=\sum_\xi a_{j,\xi}e(x\cdot\xi-th_j(\xi)),\qquad
 V_j=\sum_\xi v_j(\xi)a_{j,\xi}e(x\cdot\xi-th_j(\xi)).
\]
Put $Z_j:=\binom{u_j}{V_j}$ and $Z:=[Z_0,\ldots,Z_d]$.
For $\epsilon>0$ let
\[
 \rho:=\epsilon+\sum_j|u_j|^2,\qquad
 m:=\Rea\sum_j\overline{u_j}V_j,\qquad
 S:=\Rea\sum_j V_jV_j^* .
\]
With $\kappa:=1/(4\pi)$ we have
\begin{equation}\label{laws}
 \rho_t=-\Div m,\qquad
 m_t=-\Div\big(S-\kappa^2 A D^2\rho\,A\big),
\end{equation}
where divergence is taken by rows. Indeed, for a pair of frequencies
$\xi,\eta$ in the $j$th sum, put $b=(v_j(\xi)+v_j(\eta))/2$.
The first identity follows from $h_j(\xi)-h_j(\eta)=b\cdot(\xi-\eta)$.
For the second observe that
\[
 bb\tp=\tfrac12\big(v_j(\xi)v_j(\eta)\tp+v_j(\eta)v_j(\xi)\tp\big)
        +\tfrac14 A(\xi-\eta)(\xi-\eta)\tp A .
\]
The last term gives the second derivative in \eqref{laws}.

Take $\phi$ as in \eqref{MA} for this $\rho$ with $B$ fixed. To
pair the momentum flux with $H-B$ we consider
\[
                  F(t):=\int_{\T}m\cdot\nabla\phi\dd x .
\]
\begin{lemma}\label{time}
At every time $t$ one has
\begin{equation}\label{flux}
 d\int_{\T}|\det Z|^{2/d}\dd x
           \leq F'(t)+\int_{\T}B:S\dd x .
\end{equation}
\end{lemma}

\begin{proof}
Differentiating \eqref{MA} in $t$ and using the first equation
in \eqref{laws} gives $\Div(K_H\nabla\phi_t+m)=0$. Testing against
$\phi_t$ and using $K_H^{-1}=H/\rho$ gives
\begin{equation}\label{square}
 \int_{\T}m\cdot\nabla\phi_t\dd x
  =\int_{\T}\big(2m\cdot\nabla\phi_t+K_H[\nabla\phi_t]\big)\dd x
  \geq-\int_{\T}\frac{H[m]}{\rho}\dd x .
\end{equation}
For the other term in $F'$ we integrate the second equation
in \eqref{laws} against $\nabla\phi$. Since $D^2\phi=H-B$ and
the integral of $D^2\rho$ is zero, we obtain
\begin{equation}\label{before}
 F'+\int_{\T}B:S\dd x
 \geq\int_{\T}\left(H:S-\frac{H[m]}{\rho}\right)\dd x
        -\kappa^2\int_{\T}(AHA):D^2\rho\dd x .
\end{equation}
To see how the last term enters, write
\[
 D^2\rho=\rho D^2\log\rho+\frac{\nabla\rho\,\nabla\rho\tp}{\rho}.
\]
By Lemma~\ref{sign} the right hand side of \eqref{before} is at least
\begin{equation}\label{after}
       \int_{\T}\left(H:S-\frac{H[m]+\kappa^2 H[A\nabla\rho]}{\rho}
                   \right)\dd x .
\end{equation}

Now $V_j=b_j u_j+(2\pi i)^{-1} A\nabla u_j$. In particular
\[
 z:=\sum_j\overline{u_j}V_j=m-i\kappa A\nabla\rho .
\]
Thus the two subtracted terms in \eqref{after} give exactly
$H[z]/\rho$. To finish, write
\[
  \mathcal G:=ZZ^*+\epsilon\ee_0\ee_0\tp
  =\begin{pmatrix}\rho&z^*\\ z&G\end{pmatrix},
  \qquad C:=G-zz^*/\rho ,
\]
where $\ee_0$ is the first coordinate vector in $\R^{d+1}$.
The Schur complement $C$ is positive semidefinite and
$\rho\det C=\det\mathcal G$. Since $\Rea G=S$ and $\det H=\rho$,
the arithmetic-geometric mean inequality gives
\begin{align*}
 H:S-H[z]/\rho
 &=\tr(H^{1/2}CH^{1/2})\\
 &\geq d(\det H\det C)^{1/d}
   =d(\det\mathcal G)^{1/d}\geq d|\det Z|^{2/d}.
\end{align*}
Here the last inequality follows by expanding in the upper left
entry of $\mathcal G$. The additional term in its determinant is
$\epsilon\det G\geq0$. Notice that the factor $\rho$ in
$\det\mathcal G=\rho\det C$ is exactly the one supplied by
$\det H$ in the arithmetic-geometric mean inequality. This proves
\eqref{flux}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{detest}]
Let $\T=\R^d/(LP\Z^d)$, $D=|\det P|$ and
$M_L=\sum_j\|u_j\|_{L^2(\T)}^2$. Choose
\[
 B=\beta P^{-\mathsf T}P^{-1},\qquad
 \beta=L^{-1}\big((M_L+\epsilon|\T|)D\big)^{1/d}.
\]
Then $\det B=M_L/|\T|+\epsilon$ as required. Applying
\eqref{gradient} to the columns of $LP$ gives
$|(P\tp\nabla\phi)_i|\leq L\beta/2$. Consequently
\begin{equation}\label{ends}
 |F|\leq\frac{L\beta}{2}\sum_{i,j}\|u_j\|_2\|(P^{-1}V_j)_i\|_2,
 \qquad
 \int_{\T}B:S\dd x=\beta\sum_{i,j}\|(P^{-1}V_j)_i\|_2^2 .
\end{equation}
Here we wrote $m\cdot\nabla\phi=(P^{-1}m)\cdot(P\tp\nabla\phi)$.
All the norms in \eqref{ends} are independent of time. Integrating
\eqref{flux} over a bounded interval $I$ and letting
$\epsilon\downarrow0$ gives
\begin{align}
 d\int_I\int_{\T}|\det Z|^q\dd x\dd t
 &\leq (M_LD)^{1/d}\sum_{i,j}
 \left(\|u_j\|_2\|(P^{-1}V_j)_i\|_2
       +\frac{|I|}{L}\|(P^{-1}V_j)_i\|_2^2\right).
 \label{periodic}
\end{align}

Since no support condition is required in \eqref{basic}, we first
prove it for smooth compactly supported data on $\R^d$, with
$E_j$ integrated over $\R^d$. Take
\[
 a_{j,\xi}=\frac{f_j(\xi)}{L^dD},\qquad
             \xi\in L^{-1}P^{-\mathsf T}\Z^d .
\]
As $L\to\infty$, the columns $Z_j$ converge locally uniformly to
$E_j(N_j f_j)$ by Riemann summation. By orthogonality, the spatial
norms in \eqref{periodic} converge to the corresponding frequency
norms in \eqref{basic}. Restrict the integral to any fixed spatial
box, which lies in the centered period cell for all sufficiently
large $L$. Let $L\to\infty$ and then exhaust space and time.
This proves \eqref{basic} for smooth data. Extend the original
$f_j$ by zero and approximate them in $L^2$ by smooth functions
supported in a fixed bounded region. The columns converge pointwise
by Cauchy--Schwarz, so Fatou's lemma proves \eqref{basic}.
\end{proof}

\section{The dependence on transversality}\label{volume}

Suppose first that we only want to prove \eqref{goal} for fixed
transverse sets. By homogeneity take $\|f_j\|_2=1$.
In the frequency integral for $\D$ the multiplier is $\Delta$. Extend $1/\Delta$ from the product of the sets to a
smooth function of compact support by cutting off near $\Delta=0$
and outside a large cube. Expand this function in a Fourier series
on a larger cube. Each character multiplies the $d+1$ inputs by
separate factors of modulus one. Thus Proposition~\ref{detest}
with $P=I$, applied to the modified inputs, gives \eqref{goal}
since the Fourier coefficients are in $\ell^q$ and
$|\sum a_k|^q\leq\sum |a_k|^q$.

There are two issues with using this argument to prove
\eqref{mainest}. The bound for $\D$ depends on the individual
velocities, and the Fourier coefficients may be large when
$\theta$ is small. We address these in turn. Since dividing by
$\Delta$ costs $\theta^{-2/d}$ in the integral, we need to gain
$\theta^{1/d}$ in the estimate for $\D$ when the inputs have norm
one. The following lemma gives exactly this gain. Throughout this
section it suffices that \eqref{basic} hold up to a dimensional
constant.

\begin{lemma}\label{mean}
Assume \eqref{basic} holds up to a dimensional constant for all
inputs and all $P,a$. Suppose $\|f_j\|_2=1$ and choose $\xi_j$
independently with probability densities $|f_j|^2$. Then
\begin{equation}\label{averaged}
 \Int|\D(f_0,\ldots,f_d)|^q\dd x\dd t
       \lesssim_d\big(\E|\Delta(\xi_0,\ldots,\xi_d)|^2\big)^{1/(2d)} .
\end{equation}
\end{lemma}
\begin{proof}
Put $n=d+1$, $X_j=v_j(\xi_j)$ and $B_j=\E[N_j(\xi_j)N_j(\xi_j)\tp]$.
If $\sum_j B_j$ is singular, the normals lie almost surely in a
fixed proper subspace and the determinant on the left vanishes.
Otherwise we translate and rescale the velocities so that their
weighted second moment matrix is the identity. We are free to
choose the weights since multiplying the inputs by constants with
product one leaves $\D$ unchanged. Given $s_j>0$ with
$\prod_j s_j=1$, let
\[
 T=\sum_j s_j,\qquad a=\frac1T\sum_j s_j\E X_j,\qquad
 P^2=\sum_j s_j\E\big[(X_j-a)(X_j-a)\tp\big],
\]
where $P$ is the positive definite square root. Indeed subtracting
$a$ from the velocities makes the matrix $\sum_j s_j B_j$ block
diagonal by a congruence of determinant one, with blocks $T$ and
$P^2$. In particular
\begin{equation}\label{block}
        \det\Big(\sum_j s_j B_j\Big)=T(\det P)^2 .
\end{equation}

Apply \eqref{basic} to $s_j^{1/4}f_j$, so each product of two
norms acquires a factor of $\sqrt{s_j}$. Now
$M=\sum_j\sqrt{s_j}\leq\sqrt{nT}$ and for each $i$ the sum
over $j$ in \eqref{basic} is
\[
 \sum_j\sqrt{s_j}\big(\E|(P^{-1}(X_j-a))_i|^2\big)^{1/2}
 \leq\sqrt n,
\]
since the squares of the summands add up to one by the choice of
$P$. It follows from \eqref{block} that the left hand side of
\eqref{averaged} is at most a dimensional constant times
\[
        \inf_{s_j>0,\,\prod_j s_j=1}
        \det\Big(\sum_j s_j B_j\Big)^{1/(2d)} .
\]

We use Gurvits's inequality \cite[Corollary~2.5]{Gurvits} in its
determinantal form. If $B_0,\ldots,B_d$ are positive semidefinite
$n$ by $n$ matrices, then for $p(s)=\det(\sum_j s_jB_j)$,
\[
      \inf_{s_j>0,\,\prod_j s_j=1}p(s)
          \leq\frac{n^n}{n!}\,[s_0\cdots s_d]p(s),
\]
where the brackets denote the coefficient of the indicated monomial.
Indeed $p$ has nonnegative coefficients by Cauchy--Binet, and when
$\sum_j B_j$ is positive definite, $\sum_j s_jB_j$ has positive
definite Hermitian part for $\Rea s_j>0$.

To identify the coefficient, expand the determinant by columns.
A term containing $s_0\cdots s_d$ uses one column from each
$B_j$, so the coefficient is linear in each matrix. By independence
we can
therefore replace the matrices by $N_j(\xi_j)N_j(\xi_j)\tp$ and
then take the expectation. For these rank one matrices the polynomial
is just $s_0\cdots s_d\,\Delta^2$, proving the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By homogeneity take $\|f_j\|_2=1$. We choose coordinates on each
set of normals separately. From $N_j(U_j)$ choose a basis of its
span whose parallelepiped has volume at least half the supremum
over all such bases. Write $y_j(\xi)$ for the coordinates of
$N_j(\xi)$ in this basis, appending zeros to give a vector in
$\R^n$, $n=d+1$. Each coordinate has absolute value at most two,
as is seen by replacing the corresponding basis vector by $N_j(\xi)$.

In these coordinates $\Delta/\theta$ is a multilinear polynomial
$Q(y_0,\ldots,y_d)$ with coefficients bounded by $K$. In fact
each coefficient is either zero or the determinant of $d+1$ of
the chosen normals divided by $\theta$. Let $\psi$ be smooth, zero
near zero, and equal to $1/s$ for $1\leq |s|\leq K$. Multiply
$\psi(Q)$ by a smooth cutoff supported in $(-4,4)^{n^2}$ and
equal to one on $[-2,2]^{n^2}$. Expanding in a Fourier series gives
on $\prod_j U_j$
\begin{equation}\label{invert}
 \frac{\theta}{\Delta}
       =\sum_{\ell\in(\Z^n)^n}c_\ell
       \prod_{j=0}^d e\big(\ell_j\cdot y_j(\xi_j)/8\big),\qquad
 |c_\ell|\lesssim_{d,K,m}(1+|\ell|)^{-m}
\end{equation}
for every positive integer $m$. The uniformity follows since all
derivatives of any fixed order of $Q$ on the cube are bounded in
terms of $d$ and $K$.

Write $f_{j,\ell_j}$ for $f_j$ multiplied by the corresponding
character in \eqref{invert}. Expanding $\D$ under the integral gives
\[
 \theta\prod_{j=0}^d E_j f_j
   =\sum_\ell c_\ell\D(f_{0,\ell_0},\ldots,f_{d,\ell_d}).
\]
The probability densities in Lemma~\ref{mean} are unchanged. Thus
by \eqref{comp} and \eqref{averaged},
\[
 \theta^q\Int\prod_j|E_j f_j|^q\dd x\dd t
       \lesssim_d (K\theta)^{1/d}\sum_\ell |c_\ell|^q
       \lesssim_{d,K}\theta^{1/d}.
\]
Since $q=2/d$ this is \eqref{mainest}.
\end{proof}

\section{The best constant on small sets}\label{sharp}

For the quadratic phases \eqref{quadratic}, fix points $p_0,\ldots,p_d$
and write $w_j=v_j(p_j)$. Let
\[
    P=[w_1-w_0,\ldots,w_d-w_0],\qquad D=|\det P|>0 .
\]
It is natural to measure the size of each set relative to this
simplex. We denote by $C(U_0,\ldots,U_d)$ the least constant in
\eqref{goal}.

\begin{proposition}\label{best}
Suppose $p_j$ is a point of density of $U_j$ and
\[
          |P^{-1}(v_j(\xi)-w_j)|\leq r\qquad(\xi\in U_j).
\]
For $0<r<r_d$ we have
\[
  1\leq D^{1/d}C(U_0,\ldots,U_d)
       \leq 1+O_d(r^{1/2}+r^{2/d}).
\]
\end{proposition}
\begin{proof}
For the upper bound make the sign reduction of
Section~\ref{detsec}, reflecting the corresponding $p_j$ and $U_j$.
This leaves $w_j$ unchanged. Take all norms equal to one and
apply \eqref{basic} with $a=w_0$ to
$r^{-1/4}f_0,f_1,\ldots,f_d$. For these inputs $M=r^{-1/2}+d$,
and for each $i$ the sum over $j$ in \eqref{basic} is at most
$1+dr+r^{1/2}$, since $P^{-1}(w_j-w_0)$ is the $j$th coordinate
vector for $j\geq1$. Dividing by $r^{-q/4}$ gives
\[
   \Int|\D(f_0,\ldots,f_d)|^q\dd x\dd t
           \leq D^{1/d}(1+O_d(r^{1/2})).
\]
Write $v_j=w_j+rP y_j$. For $|y_j|\leq 2$,
\[
 \frac{\Delta}{\det P}
    =\det[\ee_j+r(y_j-y_0)]_{j=1}^d .
\]
It follows that $(\det P)/\Delta-1$ is $O_d(r)$ in every fixed
smooth norm, with constants also depending on the order. Expanding
just this difference with a cutoff as in \eqref{invert} costs
$O_d(r^q)$ in the sum of the $q$th powers of the coefficients.
In fact, if $c_\ell$ are the coefficients of this difference,
the estimate for $\D$ also holds for each tuple of modulated
inputs. Hence
\[
 D^q\Int\prod_j|E_j f_j|^q\dd x\dd t
   \leq D^{1/d}(1+O_d(r^{1/2}))
             \left(1+\sum_\ell |c_\ell|^q\right),
\]
which gives the upper bound.

For the lower bound we use only differentiability of the phases.
For smooth compactly supported functions $g_j$ of norm one put
\[
 f_j(\xi)=s^{d/2}g_j(s(\xi-p_j))\,1_{U_j}(\xi).
\]
As $s\to\infty$ the density assumption and a change of variables give
\[
        s^{d/2}|E_j f_j(st,sx)|\longrightarrow
                 |\check g_j(x-tw_j)| ,
 \qquad \check g_j(x):=\int_{\R^d}g_j(\xi)e(x\cdot\xi)\dd\xi .
\]
Indeed the discarded part of the rescaled support has measure
tending to zero and the constant phase factor has modulus one. The powers of $s$ cancel in \eqref{goal}.
Fatou's lemma and Plancherel therefore give
\begin{equation}\label{flat}
 C(U_0,\ldots,U_d)\geq
        \Int\prod_j |G_j(x-tw_j)|^q\dd x\dd t
\end{equation}
for arbitrary unit vectors $G_j\in L^2(\R^d)$, by approximation.

Use the coordinates $(t,x)=\sum_{j=0}^d y_j(1,w_j)$, with absolute
Jacobian $D$. For each $j$ the map from $(y_k)_{k\ne j}$ to
$x-tw_j=\sum_{k\ne j}y_k(w_k-w_j)$ also has absolute Jacobian $D$.
We can thus choose $G_j$ by setting
\[
          G_j(x-tw_j)=D^{-1/2}\prod_{k\ne j}1_{[0,1]}(y_k).
\]
These functions have norm one and \eqref{flat} gives $D^{-1/d}$.
\end{proof}

In particular for the phases \eqref{quadratic} and sets of positive
measure, \eqref{goal} holds with a finite constant if and only if
$\operatorname*{ess\,inf}_{\prod_j U_j}|\Delta|>0$. Indeed the
lower bound above applies at every tuple of density points with
nonzero determinant. If the corresponding normals span a space
$W$ of dimension $k<d+1$, consider a box of side length $R$ in
$W$ and side length one in $W^\perp$. Its image under each map
$(t,x)\mapsto x-tw_j$ has measure $O(R^{k-1})$ since the kernel
lies in $W$. Taking the normalized indicators of these images in
\eqref{flat} gives a lower bound of order $R^{(d+1-k)/d}$.
Conversely an essential lower bound holds everywhere on the
product of the density points in the sets by continuity, so
Theorem~\ref{main} applies after discarding null sets.
The same argument gives this characterization for the phases
of Theorem~\ref{smooth}.

\section{Allowing different multiples of the quadratic form}\label{scalars}

We record a variation of Theorem~\ref{main} which holds in every
dimension. It also explains how one can use the argument when the
cancellation in \eqref{after} is no longer exact.

\begin{corollary}\label{multiples}
Theorem~\ref{main} continues to hold if
$\sigma_j\in\{-1,1\}$ in \eqref{quadratic} is replaced by a real
number with $1\leq|\sigma_j|\leq 1+\delta_d$, where $\delta_d>0$ is
sufficiently small.
\end{corollary}
\begin{proof}
We may suppose $\sigma_j>0$. We first observe that
\begin{equation}\label{coercive}
 \int_{\T}\left(\frac{H[A\nabla\rho]}{\rho}
       +\rho H^{-1}[\nabla\tr(AH)]\right)\dd x\leq 4d\,\Q .
\end{equation}
In fact the expression in \eqref{sumofsquares} is at least
$\frac12\sum_{i,j,k}\alpha_i^2 T_{ijk}^2$. To see this average
over cyclic permutations and use
\[
 \sum_{\rm cyc}(\alpha_i+\alpha_j)^2
 =\alpha_i^2+\alpha_j^2+\alpha_k^2+(\alpha_i+\alpha_j+\alpha_k)^2 .
\]
In the same coordinates the two terms on the left of
\eqref{coercive}, divided by $\rho$, are
$\sum_i\alpha_i^2(\sum_j T_{ijj})^2$ and
$\sum_i(\sum_j\alpha_j T_{ijj})^2$. Now use Cauchy--Schwarz.

Put $\rho_j=|u_j|^2$, $c=m/\rho$ and
\[
 \V:=H:S-H[m]/\rho=\epsilon H[c]+\sum_j H[V_j-cu_j],
 \qquad V_*:=\int_{\T}\V\dd x .
\]
Since $\Ima(\overline{u_j}(V_j-cu_j))=-\kappa\sigma_j A\nabla\rho_j$,
Cauchy--Schwarz gives
\[
 \kappa^2 H[A\nabla\rho]\leq\rho\V,\qquad
 \kappa^2 H[A\nabla R]\lesssim \delta_d^2\rho\V,\qquad
 R:=\sum_j(\sigma_j^2-1)\rho_j .
\]
The only change in \eqref{before} is the replacement of $D^2\rho$
by $D^2(\rho+R)$. The additional term, integrated by parts once,
is
\[
 \kappa^2\int_{\T} A\nabla R\cdot\nabla\tr(AH)\dd x
        =O_d\big(\delta_d\kappa\sqrt{V_*\Q}\big)
\]
by \eqref{coercive}. On the other hand, writing
$I=\int_{\T}H[A\nabla\rho]/\rho\dd x$, we have
$\kappa^2 I\leq V_*$ and $I\leq4d\Q$. Hence the original right hand
side of \eqref{before} satisfies
\[
 V_*-\kappa^2 I+\kappa^2\Q
          \geq (8d)^{-1}V_*+\tfrac12\kappa^2\Q .
\]
This absorbs the error for $\delta_d$ small, leaving a constant times
$V_*$. Since $H[m]\leq H[z]$, the Schur complement argument in
Lemma~\ref{time} gives $\V\geq d|\det Z|^{2/d}$. This proves
\eqref{flux} up to a dimensional constant, which suffices for the
rest of the proof.
\end{proof}

\section{Two identities in the plane}\label{two}

We turn to Theorem~\ref{smooth}. In this section and the next $d=2$. For different
phases we cannot recover $A\nabla\rho$ from the imaginary part
of a single vector as in Lemma~\ref{time}. Instead, we will use
a stronger sign for the term involving $D^2\rho$ in
\eqref{before}. We then use a second identity to estimate the
error due to the variation of the Hessians of the phases.

Keep the notation of \eqref{MA} and put
\[
      T_{ijk}:=\partial_{ijk}\phi,\qquad
      W:=\sum_{a,b=1}^2 H^{-1}[\nabla H_{ab}].
\]
We write $\Delta_x$ for the spatial Laplacian.

\begin{lemma}\label{pressure}
One has
\[
 -\int_{\T}\rho\,\Delta_x^2\phi\dd x
   =\frac23\int_{\T}\rho W\dd x
      +\frac13\int_{\T} K_H[\nabla\tr H]\dd x .
\]
\end{lemma}
\begin{proof}
For a unit vector $v$ put $u=\partial_v\phi$. Since
$\nabla H[v]=(D^2u)v$ and cofactor columns have zero divergence,
\[
 H[v]\det D^2u=\Div\left(\tfrac12 H[v]^2(\cof D^2u)v\right).
\]
Thus its integral vanishes. Denote normalized angular average by
$\E_v$. We claim that
\begin{equation}\label{angular}
 \nabla\rho\cdot\nabla\tr H
 -\tfrac83\E_v\big[H[v]\det D^2\partial_v\phi\big]
   =\tfrac23\rho W+\tfrac13 K_H[\nabla\tr H].
\end{equation}
To verify this choose orthonormal coordinates in which $H$ is
diagonal at the point, with entries $a,b$, and let
$(p,q,r,s)=(T_{111},T_{112},T_{122},T_{222})$. Then
\begin{align*}
 \nabla\rho\cdot\nabla\tr H&=(bp+ar)(p+r)+(bq+as)(q+s),\\
 8\E_v\big[H[v]\det D^2\partial_v\phi\big]
        &=(3a+b)(pr-q^2)+(a+3b)(qs-r^2),\\
 \rho W&=b(p^2+2q^2+r^2)+a(q^2+2r^2+s^2).
\end{align*}
The middle equality uses $\E_v v_1^4=3/8$ and
$\E_v v_1^2v_2^2=1/8$. Substitution gives \eqref{angular}.
Integrating \eqref{angular} and using $\Delta_x\tr H=\Delta_x^2\phi$
proves the identity.
\end{proof}

In estimating the error we will integrate a fourth derivative
of $\phi$ by parts. For this we want to express it as a divergence
in such a way that the resulting vector field is controlled in
the norm given by $H^{-1}$. The two eigenvalues of $H$ may be
of very different sizes. We use the freedom to add a rotated
gradient to the vector field.

\begin{lemma}\label{correction}
Let $C$ be a constant symmetric matrix with
$\tfrac12 I\leq C\leq2I$ and let $R=(R_{iabc})$ be a real constant
array. There is a smooth periodic vector field $Y$, linear in $R$,
such that
\begin{equation}\label{divergence}
 \Div(CY)=\sum_{i,a,b,c}R_{iabc}\partial_{iabc}\phi,
 \qquad |H^{-1/2}Y|\lesssim |R|\sqrt W .
\end{equation}
The same bound holds after any fixed number of derivatives of
$Y$ with respect to $C$, with a constant depending only on the
order.
\end{lemma}

\begin{proof}
Write $X_i=\sum_{a,b,c}R_{iabc}T_{abc}$ and denote rotation through
$\pi/2$ by $J$. For any smooth scalar function $\psi$ of $H$,
\[
              Y=C^{-1}\big(X+J\nabla\psi(H)\big)
\]
has the desired divergence. We choose $\psi$ to cancel the
component of $Y$ in the direction of the smaller eigenvalue
when all three indices of $T$ are in the other direction.

Let $\lambda\geq\mu>0$ be the eigenvalues of $H$ and, when they
are distinct, let $v$ be a unit eigenvector of $\lambda$ and
$w=Jv$. Write $R[v^3]_i=\sum_{a,b,c}R_{iabc}v_av_bv_c$.
Choose a smooth cutoff $\chi$ equal to one on $[0,1/3]$ and
zero on $[1/2,1]$, and put
\[
 \psi(H)=-\chi(\mu/\lambda)\lambda
       \frac{w\cdot C^{-1}R[v^3]}{w\cdot C^{-1}w}.
\]
This is unchanged on replacing $v$ by $-v$, and we set it equal
to zero near repeated eigenvalues. Its first derivative in $H$
is $O(|R|)$ by homogeneity, since on $\lambda=1$ the eigenvalue
gap on the support of $\chi$ is at least $1/2$. The same assertion
holds after differentiation with respect to $C$.

Thus $|Y|\lesssim |R|\,|T|$, which suffices if $\mu\geq\lambda/3$.
Otherwise in the eigenbasis every component of $T$ with at least
one $w$ index is bounded by $\sqrt{\mu W}$. Indeed in these coordinates
$W=\sum_{a,b}(T_{vab}^2/\lambda+T_{wab}^2/\mu)$, and by symmetry
we can put the $w$ index first.
By linearity in $T$ at fixed $H$ it remains to consider
$T=t\,v^{\otimes3}$. For this term $\partial_i H=tv_i vv\tp$,
so the eigenvectors are stationary and $\nabla\lambda=tv$. Hence
\[
 Y=t C^{-1}\left(R[v^3]-w
        \frac{w\cdot C^{-1}R[v^3]}{w\cdot C^{-1}w}\right).
\]
The last vector is perpendicular to $w$ for every $C$. Thus
applying $H^{-1/2}$ costs only $\lambda^{-1/2}$, and
$|t|\leq\sqrt{\lambda W}$. Differentiation in $C$ preserves
this orthogonality, proving the lemma.
\end{proof}

\section{Proof of Theorem~\ref{smooth}}\label{end}

We will prove \eqref{basic} up to an absolute constant. As before
we may take $a=0$ and $\sigma_j=1$. We work first with finite
sums $u_j,V_j$ on $\T$ as in Section~\ref{detsec}, with frequencies
in the unit disk.

For a pair of frequencies $\xi,\eta$ write, suppressing the index
of the phase,
\[
 z=\xi-\eta,\quad v=\nabla h,\quad
 b=\frac{v(\xi)+v(\eta)}{2},\quad
 w=\int_0^1v(\eta+sz)\dd s,\quad r=b-w.
\]
In the proof of \eqref{laws} we used the fact that $b=w$.
Here $w$ gives the conservation of mass, since
$h(\xi)-h(\eta)=w\cdot z$, whereas $b$ gives the matrix in the
proof of Lemma~\ref{time}. We will use $2b-w$ in the definition
of $F$. The reason for this choice is the identity
\begin{equation}\label{velocities}
 (2b-w)\odot w=v(\xi)\odot v(\eta)
         +\tfrac14(v(\xi)-v(\eta))^{\otimes2}-r^{\otimes2},
\end{equation}
where $a\odot b=(ab\tp+ba\tp)/2$ and $a^{\otimes2}=aa\tp$.
Thus the error due to the difference of the two velocities is
quadratic in $r$.

\smhead{Averages of translates}
A smooth multiplier in $\xi,\eta$ can be expanded in a Fourier
series at the expense of translating the two waves separately.
To allow for these translations we include in our density a
weighted sum of translates of each $|u_j|^2$. Let
$\omega_k=c_0(1+|k|^2)^{-2}$, $k\in\Z^2$, where $c_0$ is chosen
so that $\sum_k\omega_k=1$. For a scalar, vector or matrix
multiplier $s$ write
\[
 [s]_j:=\sum_{k\in\Z^2}\omega_k\sum_{\xi,\eta}
 s(\xi,\eta)a_{j,\xi}\overline{a_{j,\eta}}\,
 e\big((x+k/4)\cdot(\xi-\eta)-t(h_j(\xi)-h_j(\eta))\big).
\]
Any additional $x$ dependence in $s$ is evaluated at the original point $x$.
In particular $[1]_j=\sum_k\omega_k|u_j(t,x+k/4)|^2$. Put
\[
 \rho=\epsilon+\sum_j[1]_j,\quad m=\sum_j[w]_j,\quad
 m_0=\sum_j[b]_j,\quad S=\sum_j[v(\xi)\odot v(\eta)]_j.
\]
All these quantities are real. Choose $\phi,H$ as in \eqref{MA}
and set
\[
 F(t)=\int_{\T}(2m_0-m)\cdot\nabla\phi\dd x,\qquad
              \V=H:S-H[m_0]/\rho .
\]
Writing $c=m_0/\rho$, $u_{j,k}=u_j(t,x+k/4)$ and
$V_{j,k}=V_j(t,x+k/4)$ we have
\begin{equation}\label{variance}
       \V=\epsilon H[c]+\sum_{j,k}\omega_k H[V_{j,k}-c u_{j,k}].
\end{equation}

\smhead{Differentiating in time}
Termwise differentiation gives
\[
 \rho_t=-\Div m,\qquad
 (2m_0-m)_t=-\Div\sum_j[(2b-w)w\tp]_j .
\]
As in \eqref{square}, $\Div(K_H\nabla\phi_t+m)=0$, so
\begin{align*}
 \int_{\T}(2m_0-m)\cdot\nabla\phi_t\dd x
 &=\int_{\T}\big(2m_0\cdot\nabla\phi_t+K_H[\nabla\phi_t]\big)\dd x\\
 &\geq-\int_{\T}H[m_0]/\rho\dd x.
\end{align*}
Only the symmetric part of the momentum flux contributes when
paired with $D^2\phi$. In \eqref{velocities} separate off the
term $z^{\otimes2}/4$, which gives $-\kappa^2D^2\rho$ upon
summation. The remaining multiplier, apart from the term giving
$S$, is
\[
 L(\xi,\eta):=\tfrac14\big((v(\xi)-v(\eta))^{\otimes2}
                       -z^{\otimes2}\big)-r^{\otimes2}.
\]
Since $L(\xi,\xi)=0$, the integral of $B:[L]_j$ vanishes by
orthogonality.
It follows that
\begin{equation}\label{pert}
 F'+\int_{\T}B:S\dd x\geq
       \int_{\T}\V\dd x-\kappa^2\int_{\T}\rho\,\Delta_x^2\phi\dd x
         +\cR,\qquad
 \cR:=\sum_j\int_{\T}H:[L]_j\dd x .
\end{equation}
Here we used $\int H:D^2\rho=\int \rho\,\Delta_x^2\phi$.

\begin{lemma}\label{error}
With $W$ as in Section~\ref{two} one has
\[
            |\cR|\lesssim\delta
                  \int_{\T}\sqrt{\rho W\V}\dd x .
\]
\end{lemma}
\begin{proof}
Put
\[
 C(\xi,\eta):=\int_0^1 D^2h(\eta+sz)\dd s .
\]
Then $Cz=v(\xi)-v(\eta)$ and $C-I$ has $C^{16}$ norm $O(\delta)$
for $|\xi|,|\eta|\leq3/2$. Also, by two integrations by parts,
\[
             r=\tfrac12\int_0^1s(1-s)D^3h(\eta+sz)[z,z]\dd s .
\]
In particular we can write, summing repeated indices,
\[
         L_{ia}(\xi,\eta)=R_{iabc}(\xi,\eta)z_b z_c,\qquad
                 \|R\|_{C^{12}}\lesssim\delta .
\]
For the first difference in $L$ expand $(Cz)^{\otimes2}-z^{\otimes2}$
using $C-I$, and for $r^{\otimes2}$ keep two of the four factors
of $z$ in the coefficient.

Moving $z_b z_c$ onto $H_{ia}$ by integration by parts gives
\[
 \cR=-\frac1{4\pi^2}\sum_j\int_{\T}
             [R_{iabc}\partial_{iabc}\phi]_j\dd x .
\]
Apply Lemma~\ref{correction} for each $\xi,\eta$ with these $C,R$.
We can then integrate the divergence by parts to obtain
\begin{equation}\label{difference}
 \cR=\frac{i}{2\pi}\sum_j\int_{\T}
     [(v(\xi)-v(\eta))\cdot Y(x,\xi,\eta)]_j\dd x .
\end{equation}
The role of $C$ in Lemma~\ref{correction} is to turn $\xi-\eta$
into $v(\xi)-v(\eta)$. We can now subtract $m_0/\rho$ from both
velocities in \eqref{difference} and use \eqref{variance}.

By the derivative bounds in Lemma~\ref{correction},
\[
 \sup_{|\xi|,|\eta|\leq3/2}
   |H^{-1/2}\partial_{\xi,\eta}^{\alpha}Y|
        \lesssim\delta\sqrt{W(x)}\qquad(|\alpha|\leq12).
\]
Insert smooth cutoffs to these two disks equal to one on the
unit disks. Expanding $H^{-1/2}Y$ on the cube $[-2,2]^4$ gives
on the support of the data
\[
     H^{-1/2}Y=\sum_{n,l\in\Z^2} b_{n,l}(x)e((n\cdot\xi+l\cdot\eta)/4),
 \qquad |b_{n,l}(x)|\lesssim
       \delta\sqrt{W(x)}(1+|n|+|l|)^{-12}.
\]
Writing $c=m_0/\rho$, put $D_{j,k}=H^{1/2}(V_{j,k}-c\,u_{j,k})$, where $H$ and
$c$ are evaluated at $(t,x)$. The vector paired with $b_{n,l}$ is
\[
 \sum_k\omega_k
   \big(D_{j,k+n}\overline{u_{j,k-l}}
                 -u_{j,k+n}\overline{D_{j,k-l}}\big).
\]
Since $\omega_{k-n}\lesssim(1+|n|)^4\omega_k$,
we have, for instance,
\[
 \sum_k\omega_k |D_{j,k+n}|^2\lesssim(1+|n|)^4\V,\qquad
 \sum_k\omega_k |u_{j,k-l}|^2\lesssim(1+|l|)^4\rho .
\]
Thus Cauchy--Schwarz bounds the norm of the vector above by
\[
           O\big((1+|n|)^2(1+|l|)^2\sqrt{\rho\V}\big).
\]
Summing in $n,l$ and integrating proves the lemma.
\end{proof}

By Lemmas~\ref{pressure} and~\ref{error}, taking $\delta$ sufficiently
small in \eqref{pert} gives
\[
 F'+\int_{\T}B:S\dd x\geq \tfrac12\int_{\T}\V\dd x .
\]
To apply the argument of Lemma~\ref{time}, replace $ZZ^*$ there by
$\sum_k\omega_k(ZZ^*)(t,x+k/4)$. If $z$ denotes the column below $\rho$ in the resulting matrix,
then $\Rea z=m_0$ and the real part of the lower diagonal block
is $S$. In this case we need only the inequality
\[
 \V=H:S-H[m_0]/\rho\geq H:S-H[z]/\rho ,
\]
since $H[z]=H[m_0]+H[\Ima z]$.
Keeping just the term $k=0$ in the positive semidefinite sum gives
$\V\geq 2\omega_0^{3/2}|\det Z|$. We have proved
\begin{equation}\label{lasttorus}
          \int_{\T}|\det Z|\dd x
            \lesssim F'+\int_{\T}B:S\dd x .
\end{equation}

\smhead{The boundary terms}
There is one further issue in deducing the sharp dependence on
$\theta$. In $F$ we have $2m_0-m=m_0+\sum_j[r]_j$. The estimate
\eqref{ends} applies to the contribution of $m_0$ by translation
invariance. An estimate of $[r]_j$ in terms of the input norm alone
would introduce a factor of $\|P^{-1}\|$, which can be arbitrarily
large. We show that for each fixed $P$ this term disappears as
the time interval increases to the real line.

Use the torus, $B$ and Riemann sums in the proof of
Proposition~\ref{detest} with $f_j$ smooth and compactly supported
in the unit disk. Write $R_{j,L}(t,x)$ for the sum defining $[r]_j$
before averaging translates. Its Euclidean counterpart is
\[
 R_j(t,x)=\iint r(\xi,\eta)f_j(\xi)\overline{f_j(\eta)}
        e\big(x\cdot(\xi-\eta)-t(h_j(\xi)-h_j(\eta))\big)
          \dd\xi\dd\eta .
\]
By translation invariance $\|[r]_j\|_1\leq\|R_{j,L}\|_1$.
We claim that
\begin{equation}\label{vanish}
 \lim_{L\to\infty}\|R_{j,L}(t,\cdot)\|_{L^1(\T)}
      =\|R_j(t,\cdot)\|_{L^1(\R^2)},\qquad
 \|R_j(t,\cdot)\|_{L^1(\R^2)}=O_{f_j,h_j}(|t|^{-1}).
\end{equation}
For the first assertion expand the cutoff multiplier $r$ in an
absolutely convergent Fourier series. Each term is a product of
two translates of waves. For fixed $t$ each translate, restricted
to the centered period cell and extended by zero, converges in
$L^2(\R^2)$ to the corresponding Euclidean translate. Indeed we
have local uniform convergence and convergence of the $L^2$ norms
by orthogonality. The products thus converge in $L^1$, and their
$L^1$ norms are bounded uniformly in the translates and in large
$L$ by Cauchy--Schwarz. This proves the first assertion.

For the second, write $r(\xi,\eta)=D_0(\xi,\eta)(v(\xi)-v(\eta))$
with $D_0$ a smooth matrix. This follows from the integral formula for
$r$ and the identity $z=C^{-1}(v(\xi)-v(\eta))$. If $\Phi$ denotes
the phase in $R_j$, then
\[
       (\nabla_\xi+\nabla_\eta)e(\Phi)
                =-2\pi i t\,(v(\xi)-v(\eta))e(\Phi).
\]
Integration by parts gives a factor $1/t$ and terms with smooth
multipliers acting on $f_j$ or its first derivatives. Expanding
the multipliers as above and using Plancherel and Cauchy--Schwarz
bounds each such term in $L^1$, proving \eqref{vanish}.

Finally integrate \eqref{lasttorus} on $[-T,T]$ and let
$\epsilon\downarrow0$. The integral of $B:S$ is unchanged by
the average of translates. By \eqref{gradient}, the additional
boundary terms are bounded by
\[
   O\left((M_L|\det P|)^{1/2}\|P^{-1}\|
          \sum_{\pm,j}\|R_{j,L}(\pm T,\cdot)\|_{L^1(\T)}\right).
\]
Let $L\to\infty$ first, and then $T\to\infty$. By \eqref{vanish}
these terms tend to zero. The other terms give \eqref{basic} up to
an absolute constant, exactly as in \eqref{periodic}. Approximation
and Fatou's lemma remove the smoothness assumption on the data.
Here the approximation is on the full unit disk after extending
each input by zero. Section~\ref{volume} now proves
Theorem~\ref{smooth}.

\section{Other surfaces}\label{other}

\smhead{Cylinders}
For phases which are nonlinear in only one common variable the
perturbation argument works in every dimension. The reason is that
the difference of two velocities is always in a fixed direction.

\begin{corollary}\label{curve}
Let $U_j\subset B(0,1)\subset\R^d$ and
\[
 h_j(\xi)=b_j\cdot\xi+g_j(\xi_1),\qquad
 \|g_j''-\sigma_j\|_{C^{16}([-2,2])}\leq\delta,
 \qquad \sigma_j\in\{-1,1\}.
\]
For $\delta$ sufficiently small in terms of $d$, \eqref{comp}
implies \eqref{mainest}.
\end{corollary}
\begin{proof}
Take $\sigma_j=1$ as before. Use the notation of
Section~\ref{end}, averaging only over the translates
$x+k\ee_1/4$, $k\in\Z$, with weights proportional to $(1+k^2)^{-2}$.
Write $p=\xi_1$, $s=\eta_1$ and $A=\ee_1\ee_1\tp$. Suppressing the
index $j$, we have
\[
 v(\xi)-v(\eta)=a(p,s)(p-s)\ee_1,\qquad
 a(p,s)=\int_0^1 g''(s+\tau(p-s))\dd\tau .
\]
In particular $a-1=O(\delta)$ in $C^{12}$. In \eqref{velocities}
the last two terms together are
$(\tfrac14+R(p,s))(p-s)^2 A$, with $\|R\|_{C^{12}}\lesssim\delta$,
by the integral formula for $r$ in Lemma~\ref{error}.

For any smooth $b=b(p,s)$ one has
\begin{equation}\label{one}
  \sqrt{H_{11}}\,|[b(p,s)(p-s)]_j|
     \lesssim\|b\|_{C^{12}}\sqrt{\rho\V}.
\end{equation}
Indeed expand $b/a$ with cutoffs in a Fourier series in $p,s$ and
use the proof of Lemma~\ref{error} following \eqref{difference}.
Here $H^{1/2}(v(\xi)-v(\eta))$ is $a(p,s)(p-s)H^{1/2}\ee_1$.
For $b=a$ we have the more precise bound
\[
 \sqrt{H_{11}}\left|\sum_j[a_j(p,s)(p-s)]_j\right|
 \leq 2\sqrt{\rho\V}.
\]
This follows directly from \eqref{variance} by subtracting
$c=m_0/\rho$ from both velocities and applying Cauchy--Schwarz.
Since $\partial_1\rho=2\pi i\sum_j[p-s]_j$, applying \eqref{one}
to $1-a_j$ gives
\[
  \kappa\sqrt{H_{11}}\,|\partial_1\rho|
                \leq(1+O_d(\delta))\sqrt{\rho\V}.
\]

With $\Q$ as in Lemma~\ref{sign} for $A=\ee_1\ee_1\tp$, put
\[
 \cR=\sum_j\int_{\T} H_{11}[R_j(p,s)(p-s)^2]_j\dd x .
\]
Separating the logarithmic derivative as in
\eqref{before}--\eqref{after}, we obtain in place of \eqref{pert}
\[
 F'+\int_{\T}B:S\dd x\geq V_*-\kappa^2 I+\kappa^2\Q+\cR,
 \quad V_*=\int_{\T}\V\dd x,\quad
 I=\int_{\T}H_{11}\frac{|\partial_1\rho|^2}{\rho}\dd x .
\]
For the error integrate one factor of $p-s$ onto $H_{11}$ and
use \eqref{one} with $b=R$. We obtain
\[
 |\cR|\lesssim_d\delta\int_{\T}
       \frac{|\partial_1 H_{11}|}{\sqrt{H_{11}}}\sqrt{\rho\V}\dd x
       \lesssim_d\delta\sqrt{V_*\Q},
\]
since $|\partial_1 H_{11}|^2/H_{11}\leq H^{-1}[\nabla H_{11}]$
and the latter, multiplied by $\rho$, is the first integrand in
\eqref{twoforms}. Now $I\leq 4d\Q$ by \eqref{coercive} and
$\kappa^2 I\leq (1+O_d(\delta))V_*$. As in
Corollary~\ref{multiples}, this leaves a positive multiple of
$V_*$ for $\delta$ small. Keeping the zero translate in the
matrix argument following Lemma~\ref{error} gives
$\V\geq d\,\omega_0^{(d+1)/d}|\det Z|^{2/d}$. The integration
by parts in \eqref{vanish} now uses only $\partial_p+\partial_s$,
since $r$ is a smooth multiple of $v(\xi)-v(\eta)$. Thus
\eqref{basic} follows up to a dimensional constant, and
Section~\ref{volume} finishes the proof.
\end{proof}

\smhead{Adding a graph}
Here is another simple way of obtaining examples in higher
dimensions. Given $d+1$ surfaces in $\R^{d+1}$ satisfying
\eqref{goal} with constant $C$, take the product of each surface
with $\R$. As the last surface in $\R^{d+2}$ take an arbitrary
graph $(\zeta,G(\zeta))$, $\zeta\in\R^{d+1}$, with measure
$d\zeta$. The function $G$ need only be measurable. We claim that
the endpoint estimate holds for these $d+2$ surfaces with constant
$C^{d/(d+1)}$. We may first take bounded data of bounded support
and then use approximation.

Indeed, let $y=(t,x)$ and let $s$ be the new physical variable.
At fixed $s$ the first $d+1$ extensions are $E_j f_{j,s}(y)$,
where $f_{j,s}$ is obtained by taking the inverse Fourier transform
in the new frequency variable. The last extension, denoted by
$V(y,s)$, has $L^2(dy)$ norm $\|g\|_2$ at every $s$ by Plancherel,
where $g$ is the data on the graph. By H\"older and \eqref{goal},
\[
 \int_{\R^{d+1}}\left|V(y,s)\prod_{j=0}^d E_j f_{j,s}(y)\right|^{2/(d+1)}
       \dd y
 \leq C^{d/(d+1)}\|g\|_2^{2/(d+1)}
             \prod_{j=0}^d\|f_{j,s}\|_2^{2/(d+1)} .
\]
Integrate in $s$ and apply H\"older and Plancherel. This gives the
claim. For example, in $\R^4$ we may take three cylinders over
transverse pieces of a small spherical cap in $\R^3$ and one
arbitrary graph. Where $G$ is differentiable, the last normal is
$(-\nabla G,1)$. The other normals have last coordinate zero, so
the absolute determinant is unchanged.

\smhead{Adding a hyperplane}
If the last surface is a hyperplane we can allow the other
surfaces to vary with the new frequency variable. This gives
examples on the cone. Plancherel in the new variable leads to a
sum of squares of extensions with different phases. The following
lemma allows us to estimate these sums with a constant independent
of the number of phases.

\begin{lemma}\label{vector}
For each $0\leq j\leq d$ let $E_{j,k}$ be a finite family of
extension operators. Suppose that the full collection of phases
satisfies the hypotheses on the phases in Theorem~\ref{main},
Corollary~\ref{multiples} or Theorem~\ref{smooth}, with the
same matrix $A$ in the quadratic cases. Assume \eqref{comp} for
every choice of one set and phase from each family. Then
\begin{equation}\label{vectorbound}
 \Int\prod_{j=0}^d\left(\sum_k|E_{j,k}f_{j,k}|^2\right)^{1/d}
 \dd x\dd t
 \lesssim_{d,K}\theta^{-1/d}
       \prod_{j=0}^d\left(\sum_k\|f_{j,k}\|_2^2\right)^{1/d}.
\end{equation}
\end{lemma}
\begin{proof}
After making the sign reduction separately for each input, form
the matrix $Z$ with all the columns $Z_{j,k}$. Use all the waves
in defining $\rho,m,S$ and, where needed, $m_0$. The estimates
through the Schur complement in Lemma~\ref{time} are unchanged.
By Cauchy--Binet,
\[
       \det(ZZ^*)\geq
       \sum_{k_0,\ldots,k_d}
          |\det[Z_{0,k_0},\ldots,Z_{d,k_d}]|^2 .
\]
The same argument applies to the term with zero translate in
Section~\ref{end}. In Lemma~\ref{error} sum the products of
translated waves over all the columns before applying
Cauchy--Schwarz. The uniform coefficient bound and
\eqref{variance} give the same estimate, independently of the
number of columns.

Consequently \eqref{basic} holds up to a dimensional constant with
$|\D|$ replaced by the square root of the displayed sum and with
the norms on the right taken over each family. For the latter
assertion apply Cauchy--Schwarz in $k$ in \eqref{ends}. Normalize
$\sum_k\|f_{j,k}\|_2^2=1$ for each $j$ and choose $(k,\xi)$ in
that family with law $|f_{j,k}(\xi)|^2\dd\xi$ relative to counting
measure in $k$. Lemma~\ref{mean} applies with these laws, scaling
all the inputs in a family together. Finally in \eqref{invert}
choose the basis from the union of the normals in each family.
There is now one Fourier series for all choices of columns.
Apply the triangle inequality in $\ell^2$ over $(k_0,\ldots,k_d)$
before raising to the power $2/d$. This proves \eqref{vectorbound}.
\end{proof}

The same estimate holds with integration in a parameter $r$ over
a bounded interval $J$ in place of summation in $k$, for measurable
families with supports in a fixed bounded set. Indeed, choose $N$
independent uniform points in $J$ for each family and replace each
integral by $|J|/N$ times the sum at these points. Use the first
$N$ points of a fixed independent sequence. For each $(t,x)$ the
squared extensions are integrable in $r$ by Cauchy--Schwarz.
The strong law of large numbers and Fubini give almost sure
convergence for almost every $(t,x)$ and also convergence of the
input norms. Now apply Fatou's lemma.

\begin{corollary}\label{hyperplane}
In $\R^{d+2}$ consider the hyperplane $r=0$ and the $d+1$ graphs
\[
             (-h_j(\xi,r),\xi,r),\qquad \xi\in U_j(r),\quad r\in J .
\]
Use measure $d\xi\dd r$ on the graphs and Lebesgue measure on
the hyperplane. Assume the parameter sets are bounded and measurable
and the sections $h_j(\cdot,r)$ satisfy the phase hypotheses of
Lemma~\ref{vector}. Suppose \eqref{comp} holds for the section
normals $(1,\nabla_\xi h_j(\xi_j,r_j))$ for all independent choices
of $r_j\in J$ and $\xi_j\in U_j(r_j)$. Denote the extensions of
$f_j$ on the graphs and $g$ on the hyperplane by $W_j$ and $V$,
respectively. Then
\[
 \int_{\R^{d+2}}\left|V\prod_{j=0}^d W_j\right|^{2/(d+1)}
      \lesssim_{d,K}\theta^{-1/(d+1)}
       \left(\|g\|_2\prod_{j=0}^d\|f_j\|_2\right)^{2/(d+1)} .
\]
\end{corollary}
\begin{proof}
The hyperplane extension is $V(y,s)=\check g(y)$. By Plancherel,
\[
 M_j(y):=\int_{\R}|W_j(y,s)|^2\dd s
       =\int_J |E_{j,r}(f_j(\cdot,r))(y)|^2\dd r ,
\]
where $E_{j,r}$ is the extension operator for the section at $r$.
By H\"older first in $s$ and then in $y$ the integral to be
estimated is at most
\[
 \int_{\R^{d+1}}|\check g(y)|^{2/(d+1)}
               \prod_j M_j(y)^{1/(d+1)}\dd y
 \leq \|g\|_2^{2/(d+1)}
      \left(\int_{\R^{d+1}}\prod_j M_j(y)^{1/d}\dd y\right)^{d/(d+1)} .
\]
Apply the integral form of \eqref{vectorbound}.
\end{proof}

For example take $h_j(\xi,r)=|\xi|^2/(2r)$ and
$1\leq r\leq 1+\delta_d$, with $\delta_d$ as in
Corollary~\ref{multiples}. The surfaces lie on the cone
$2\tau r+|\xi|^2=0$ in coordinates $(\tau,\xi,r)$. The Hessians
of the sections are $I/r$, so we can take $A=I/(1+\delta_d)$.
Expanding the determinant along the normal of the hyperplane
shows that the transversality condition is exactly
\[
 \theta\leq
 \left|\det\left[\frac{\xi_j}{r_j}-\frac{\xi_0}{r_0}
                         \right]_{j=1}^d\right|\leq K\theta .
\]
The power of $\theta$ for these $d+1$ cone patches and one
hyperplane is sharp. Indeed, the dilation
$(\tau,\xi,r)\mapsto(\lambda^2\tau,\lambda\xi,r)$ preserves the
cone and the hyperplane. With the data normalized in $L^2$ it
multiplies the determinant by $\lambda^d$ and the integral by
$\lambda^{-d/(d+1)}$.

In $\R^4$ take the hyperplane $r=0$ and three subsets of a
small cap about $(1,0,0,0)$ on the unit three-sphere. Up to
translation take $h_j(\xi,r)=1-\sqrt{1-|\xi|^2-r^2}$ for
$|\xi|,|r|<a$.
After rescaling by $a$ as in the introduction, the Hessians in
$\xi$ tend to $I$ in $C^{16}$ uniformly in the section parameter.
Thus the corollary applies under the same determinant condition
with the three spherical normals and the normal to the hyperplane.

\section{A discrete formulation of the multilinear restriction problem}
\label{discrete}

How much smoothness is needed in the endpoint estimate? We give a
formulation of this question involving only finite sets of integers.
The interesting point is that the constant in the discrete problem
can be specified in advance.

Write $n=d+1$ and $q=2/d$ as before. In this section we number the
coordinates from $1$ to $n$ and write $x_{\widehat j}$ for the
vector obtained by deleting the $j$th coordinate of $x$. We consider
a different coordinate plane for each graph and put
\[
 U_j f(x)=\int_{\R^d} f(\xi)
    e(x_{\widehat j}\cdot\xi+x_j h_j(\xi))\dd\xi .
\]
Here $h_j:\R^d\to\R$ is Lipschitz. A set $A_j\subset\R^n$ lies on
such a graph with Lipschitz constant at most $\gamma$ if and only if
\begin{equation}\label{chord}
 |k_j-l_j|\leq\gamma|k_{\widehat j}-l_{\widehat j}|
                   \qquad(k,l\in A_j).
\end{equation}
Indeed, for a nonempty set satisfying \eqref{chord} take
$h_j(\xi)=\inf_{k\in A_j}(k_j+\gamma|\xi-k_{\widehat j}|)$.
The triangle inequality shows that this is finite and
$\gamma$-Lipschitz, and \eqref{chord} gives equality with the
prescribed height at every projected point.

\begin{proposition}\label{equiv}
For fixed $d\geq2$ the following are equivalent.
\begin{enumerate}
\item[(i)] There exist $\gamma>0$ and $C<\infty$ such that
\begin{equation}\label{graphbound}
 \int_{\R^n}\prod_{j=1}^n|U_j f_j|^q\dd x
       \leq C\prod_{j=1}^n\|f_j\|_2^q
\end{equation}
whenever the $h_j$ have Lipschitz constants at most $\gamma$ and
the $f_j\in L^2(\R^d)$ have bounded support.
\item[(ii)] There exists $\eta>0$ such that for all finite sets
$A_j\subset\Z^n$ satisfying \eqref{chord} with $\gamma=\eta$ and
all complex coefficients, the polynomials
$P_j(x)=\sum_{k\in A_j}a_{j,k}e(k\cdot x)$ satisfy
\begin{equation}\label{exactdiscrete}
 \int_{[0,1]^n}\prod_{j=1}^n|P_j(x)|^q\dd x
      \leq \prod_{j=1}^n\left(\sum_{k\in A_j}|a_{j,k}|^2\right)^{1/d}.
\end{equation}
\end{enumerate}
\end{proposition}

For $d=2$ the question is simply whether
$\int_{[0,1]^3}|P_1P_2P_3|\leq\prod_j\|P_j\|_2$ under the chord
condition for some sufficiently small positive $\eta$. Equality
holds for single characters. When $\eta=0$ the estimate follows
from Loomis--Whitney.

\begin{proof}
Assume (i). We first prove \eqref{exactdiscrete} with constant $C$
when the sets satisfy \eqref{chord} with $\gamma/2$ in place of
$\gamma$. Choose $g\in C_c^\infty(\R)$ of norm one in $L^2$ and
put $G(\xi)=\prod_{i=1}^d g(\xi_i)$. For each $k\in A_j$ use the
function
\[
      a_{j,k}\epsilon^{-d/2}
          G\big((\xi-k_{\widehat j})/\epsilon\big)
\]
on the plane of height $k_j$. For $\epsilon$ small the projected
supports for fixed $j$ are disjoint and the union of the pieces of
planes satisfies \eqref{chord} with constant $\gamma$. Indeed,
the distances between distinct projected centers are at least one
and the supports have diameter $O_g(\epsilon)$. Extend the height
function as above and denote the sum of the data by $f_j$. Then
\[
 \|f_j\|_2^2=\sum_k|a_{j,k}|^2,\qquad
 U_j f_j(x)=\epsilon^{d/2}\check G(\epsilon x_{\widehat j})P_j(x).
\]
Each coordinate occurs in exactly $d$ of the factors $\check G$.
Since $dq=2$, the integral in \eqref{graphbound} is
\[
 \int_{\R^n}\epsilon^n\prod_{i=1}^n|\check g(\epsilon x_i)|^2
                        \prod_{j=1}^n |P_j(x)|^q\dd x .
\]
The weight has integral one. As $\epsilon\to0$ this expression
tends to the integral in \eqref{exactdiscrete}, by uniform
trigonometric approximation of the continuous periodic factor
and the Riemann--Lebesgue lemma.

We next remove $C$. Fix sets satisfying \eqref{chord} with
$\gamma/4$ and an integer $m\geq1$. For a large integer $B$ replace
each $P_j$ by
\[
                 \prod_{r=0}^{m-1}P_j(B^r x).
\]
To compare two frequencies $\sum_r B^r k_r$ and $\sum_r B^r l_r$
formed in this product, let $s$ be the largest index at which the
digits differ. Dividing their difference by $B^s$ gives
$k_s-l_s+O_{A_j}(B^{-1})$. Its projection has length at least
$1-O_{A_j}(B^{-1})$. Thus the representations are unique and the
new sets satisfy the chord condition with $\gamma/2$ for large $B$.
In particular the new coefficient norms are the $m$th powers of
the original norms.

Put $F=\prod_j|P_j|^q$. For fixed $m$ we have
\[
 \lim_{B\to\infty}\int_{[0,1]^n}\prod_{r=0}^{m-1}F(B^r x)\dd x
                 =\left(\int_{[0,1]^n}F(x)\dd x\right)^m .
\]
For a trigonometric polynomial this follows by taking the constant
coefficient, since for large $B$ only the zero frequencies can
contribute. The general case follows by uniform approximation.
We have therefore obtained \eqref{exactdiscrete} with constant
$C^{1/m}$ for every $m$. Letting $m\to\infty$ gives (ii).

Conversely assume (ii) and take $\gamma=\eta/2$. Fix an integer
$K\geq2/\eta$. For $f_j$ continuous of compact support sample the
base on $h\Z^d$ and round the height at each point to the nearest
multiple of $h/K$. The error in a difference of heights is at
most $h/K$, while two distinct base points are separated by at
least $h$. Thus after dilation by $K/h$ these frequencies are
integers satisfying \eqref{chord} with constant $\eta$.

Use coefficients $h^d f_j(hk)$, $k\in\Z^d$, and denote the
resulting sums at the original rounded frequencies by $S_j$.
They converge locally uniformly to $U_j f_j$ as $h\to0$. On the
centered cube $Q_h$ of side $K/h$, \eqref{exactdiscrete} gives
\[
 \int_{Q_h}\prod_j|S_j|^q\dd x
 \leq (K/h)^n\prod_j
        \left(h^{2d}\sum_k|f_j(hk)|^2\right)^{1/d}
 \longrightarrow K^n\prod_j\|f_j\|_2^q .
\]
Apply Fatou's lemma to the integrands extended by zero off $Q_h$.
Approximation in $L^2$ on a fixed bounded set gives (i).
\end{proof}

\smhead{One flat graph in three dimensions}
There is a simple case in which the discrete estimate follows
from uniqueness of representations. Suppose $d=2$, $0<\eta<1$
and $k_1$ is constant on $A_1$. After modulation $P_1$ is
independent of $x_1$. Put $y=(x_2,x_3)$ and write
\[
 P_2=\sum_s e(sx_1)Q_s(y),\qquad
 P_3=\sum_t e(tx_1)R_t(y).
\]
By Cauchy--Schwarz in $x_1$, Parseval, and Cauchy--Schwarz in $y$,
\[
 \int_{[0,1]^3}|P_1P_2P_3|\dd x
 \leq\|P_1\|_2\left(\sum_{s,t}\|Q_sR_t\|_2^2\right)^{1/2}.
\]
For fixed $s,t$ two representations of a frequency in $Q_sR_t$
give a difference $(u,v)$ of frequencies of $Q_s$ and the opposite
difference for $R_t$. Thus $|u|\leq\eta|v|$ and $|v|\leq\eta|u|$,
so $u=v=0$. Consequently
$\|Q_sR_t\|_2^2=\|Q_s\|_2^2\|R_t\|_2^2$ by Parseval, proving
\eqref{exactdiscrete}. The sampling argument preserves a constant
height, so the corresponding assertion for Lipschitz graphs follows
as well.

We do not know whether \eqref{exactdiscrete} holds in general.
An affirmative answer would give the endpoint estimate for smooth
transverse patches. Indeed, near each tuple of points one can make
the normals the coordinate vectors by a common linear change of
variables, and then take graph neighborhoods with arbitrarily small
slopes. For compact transverse patches a finite subdivision and
$|\sum z_i|^q\leq\sum |z_i|^q$ suffice. The uniformity in (i) is important here. In fact it suffices
in (i) to treat smooth $h_j$ with the given bound on their first
derivatives, provided $C$ is independent of the higher derivatives.
To see this, convolve each $h_j$ with a nonnegative smooth
approximate identity. The Lipschitz constants do not increase,
and the extensions converge pointwise by dominated convergence.
Now apply Fatou's lemma.

Thus to disprove this uniform estimate it would suffice to find,
for each sufficiently small $\eta>0$, a finite example for which
the ratio in \eqref{exactdiscrete} exceeds one, by however little.
This observation does not apply directly to Theorem~\ref{main},
since the separated frequency copies used in the proof need not
lie on a common paraboloid.

\end{document}